\documentclass[aps,prl,reprint,10pt,twocolumn,superscriptaddress]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,xcolor}
\definecolor{navy}{HTML}{1A486D}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\hypersetup{pdftitle={A Lower Bound on Spin Transfer across an XXZ Domain Wall at an Irrational Easy-Plane Angle},pdfauthor={Jiaxu Wen}}
\newcommand{\companionref}{Zenodo, v1.0.0 (2026), \href{https://doi.org/10.5281/zenodo.25821077}{DOI 10.5281/zenodo.25821077}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\clip}{clip}

\newcommand{\one}{\mathbf{1}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\begin{document}

\title{A Lower Bound on Spin Transfer across an XXZ Domain Wall at an Irrational Easy-Plane Angle}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 31 December 2026}

\begin{abstract}
We study spin transfer across a sharp product domain wall in the spin-$1/2$ XXZ chain with reservoir magnetizations $\pm m$, $0<m<1/2$, $J>0$, $\Delta=\cos\gamma$, $0<\gamma<\pi/2$, and $\gamma/\pi$ irrational. The two reservoirs have identical spin-flip-even spectra. For each such fixed angle we construct a spin-flip-odd probe and prove that the integrated rightward transfer across any Euler cut $X$ by time $T>0$ is at least $(maT/2)(1-|X|/(aT))_+^2$, where $a=J\sin\gamma$. Equality of the spin dipole increment to $ma^2T^2/3$ in the Euler limit is necessary and sufficient for every fixed-interval density matrix to converge in spatial-mean trace norm to an explicit stationary ensemble. We construct a stationary mixture with the same ordinary densities and currents as the reservoirs, zero magnetization, and spin current greater than $ma/2$. A two-probe identity for the actual wall excludes this mixture. The bound is attained when the rational-angle Euler limit precedes the large-denominator limit and, for fixed $m$, along subsequences on a dense residual set of irrational angles. Full-sequence equality at a general fixed irrational angle remains open.
\end{abstract}

\maketitle

\section{Introduction}

How much spin must cross a cut when two oppositely polarized magnets are joined? In the easy-plane spin-$1/2$ XXZ chain, two semi-infinite product reservoirs with opposite uniform magnetizations $\pm m$ ($0<m<1/2$) are joined across the origin at time zero. Their one-site density matrices are
\begin{equation}
\rho_x(0)=\frac{\one}{2}\pm 2m S_x^z
\propto e^{\pm h S_x^z},\!
\quad h=2\artanh(2m),
\label{eq:initial_wall}
\end{equation}
with the plus sign for $x\le 0$ and the minus sign for $x>0$. Here $S_x^\alpha=\sigma_x^\alpha/2$ ($\alpha\in\{x,y,z\}$), and the chain evolves unitarily under the nearest-neighbor Hamiltonian $H=\sum_x h_x$,
\begin{equation}
h_x=J\bigl(S_x^x S_{x+1}^x+S_x^y S_{x+1}^y+\Delta S_x^z S_{x+1}^z\bigr),
\label{eq:hamiltonian}
\end{equation}
with $J>0$, $\Delta=\cos\gamma$, and $0<\gamma<\pi/2$. The rightward spin current $j_x^z=J(S_x^x S_{x+1}^y-S_x^y S_{x+1}^x)$ obeys $i[h_x,S_x^z]=-j_x^z$ and $\partial_t S_x^z=j_{x-1}^z-j_x^z$. Take $X=x/\ell$, $t_{\rm mic}=\ell\tau$ and $\ell\to\infty$, on the infinite line or on rings with $L_{\rm ring}/\ell\to\infty$ and return seams outside the observation cones. Set $a=2c=J\sin\gamma$. The integrated transfer per Euler length across cut $X$ is
\begin{equation}
 \Phi_\ell(X,T)=\frac1\ell\int_0^{\ell T}
 \langle j_{\lfloor\ell X\rfloor}^z(t)\rangle_0\,dt .
 \label{eq:transfer}
\end{equation}
Here the average uses the initial state and physical Heisenberg evolution. Our main result for $\gamma/\pi\notin\QQ$ is
\begin{equation}
 \liminf_{\rm Euler}\Phi_\ell(X,T)\ge
 \frac{maT}{2}\left(1-\frac{|X|}{aT}\right)_+^2,\quad T>0.
 \label{eq:microbound}
\end{equation}
At the origin the lower limit of the time-averaged current is at least $ma/2$. We write $y_+=\max(y,0)$.

At rational angles $\gamma=l\pi/b$ in lowest terms, Collura, De Luca, and Viti derived hydrodynamic profiles~\cite{ColluraDeLucaViti2017} [Eqs.~(16)--(19)]. Their $b\to\infty$ limit yields a linear magnetization ramp $M_*(X,T)=-m\clip(X/(aT),-1,1)$ and integrated spin transfer across the origin $\Phi_*(0,T)=\frac{1}{2}maT$. The question here is how much of this prediction follows from the microscopic evolution at a \emph{fixed} irrational angle. Continuity at finite time does not exchange those limits. Linear-response conductivity probes a different order of scales~\cite{Agrawal2019}.

At commensurate angles, representation derivatives give spin-flip-odd conserved charges~\cite{Prosen2014,Pereira2014}. At irrational angles the corresponding auxiliary ladder is infinite. The reservoirs agree on every ordinary (spin-flip-even) real-carrier density and current. The ordered-measurement theorem of the companion preprint~\cite{WenCompanion2026} (Supplemental Material, C1, D3--D7, S1--S5, S10) then fixes the ordinary solution of generalized hydrodynamics across the junction: it stays constant. It leaves the transfer of signed spin undetermined.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{wall.pdf}
\caption{What the wall must transfer and what equality would select. (a) The blue curve is the lower bound on $2\Phi/(maT)$ at each cut. The darker shaded region is excluded. Integrating the excess $\Phi-\Phi_*$ over $X$ gives the excess spin dipole. (b) The dashed line is the initial step. The red ramp is the magnetization of the sorted equality state $\Omega_{m,v(X,T)}$ of Proposition~\ref{prop:omega}. Both panels are analytic; the red curve is conditional on equality at all cuts on the time slice.}
\label{fig:wall}
\end{figure*}

We prove Eq.~\eqref{eq:microbound} by resolving the two signs into positive rapidity measures, then sorting each rapidity separately (Fig.~\ref{fig:wall}). We use conditional Euler paths as in Ref.~\cite{WenCompanion2026}, D5--D7, D9 and BC, C6--C8. These are paths of weak density profiles, with currents conditioned on the simultaneous density readings. They represent one-time laws; no sequence of projective measurements at different times is imposed. A pathwise assertion holds almost surely under \emph{every} subsequential law. Densities have spatially weak traces at specified Euler times, while currents are spacetime readings. The absolute current includes its additive constant, fixed by a reference experiment.

At any fixed $T>0$ the single spin dipole in Theorem~\ref{thm:dipole} tests the entire spatial-mean matrix prediction. The obstacle to equality is dynamical: matching all the ordinary means permits a stationary state with current above the sorted value, but an ordered pair of ordinary probes excludes this state from almost every wall cell. The remaining estimate couples one ordinary probe to one odd probe.

Full proofs are in the Supplemental Material~\cite{SM}, Parts M, Y and Z. M1 and M12 also give the transformations for negative anisotropy (an alternate-site axial half-turn) and negative coupling (complex conjugation for the real product input).

\section{What ordinary records miss}\label{sec:ordinary}

Let $M=\langle S_x^z\rangle$ and $I=\langle j_x^z\rangle$ denote magnetization and rightward current. An ordinary record uses a finite auxiliary spin swept through an interval. It measures the phase derivative with respect to its real rapidity $u$. A record includes the auxiliary dimension and its parity. The allowed dimensions are generated by adding neighboring parents in the continued-fraction construction for $\gamma/\pi$~\cite{WenCompanion2026} (S2; BO, O2--O5). From these measurements one reconstructs occupied rows $(\rho_r,j_r)$, indexed by emitted length $r$ with its parity retained. Subtract their length-weighted sum to form the unsigned magnetic remainder
\begin{equation}
D=(d,q)=\Bigl(\frac{1}{2},0\Bigr)-\sum_r r\int (\rho_r,j_r)\,du,
\label{eq:D_def}
\end{equation}
and set $S=(M,I)$ and $Z_\pm=D\pm S$. The companion result~\cite{WenCompanion2026} (S3, S10; BO, O11--O13) gives $0\le d\le 1/2$, $d\ge |M|$ and $|q\pm I|\le V(d\pm M)$ for a common sufficiently large speed $V>a$. Write $[p,q]=p^x q^t-p^t q^x$. Truncate $D$ after $n$ records and apply the conditional two-row comparison of Ref.~\cite{WenCompanion2026} (D4--D6; BC, C8, Eqs.~(C14)--(C15)). The length moment and cone bound permit dominated convergence (M1):
\begin{equation}
\begin{aligned}
\mathfrak{a}=[D,S]
&=\lim_{n\to\infty}\omega\bigl(\widehat d_n\widehat j^z-\widehat q_n\widehat S^z\bigr),\\
B_{\rm rel}&=I-\frac{q}{d}M=\frac{\mathfrak{a}}{d}
\qquad (d>0),
\end{aligned}
\label{eq:M1}
\end{equation}
where hats denote joint invariant means inside the conditional state $\omega$. At $d=0$ both rows vanish, while at $d=|M|>0$ one of $Z_\pm$ vanishes and $\mathfrak{a}=0$. For the sharp wall $D=(m,0)$, so $|I|\le V(m-|M|)$. The ordinary data leave $B_{\rm rel}=I$ undetermined inside the fan.

A separate experiment with random-pitch reservoirs illustrates the missing information (M2). Average products of equatorial spinors $(|\uparrow\rangle+e^{i\phi_j}|\downarrow\rangle)/\sqrt{2}$ over a uniform initial azimuth and independent steps $\phi_{j+1}-\phi_j=\gamma s_j$, $s_j=\pm1$. The matched-pitch bond identity~\cite{PopkovSchuetz2017,ZhangKlumperPopkov2021} leaves an endpoint anticommutator after step averaging. Tracing the ends proves stationarity. Each nonconstant harmonic contracts by $|\cos(k\gamma)+i\eta\sin(k\gamma)|<1$ per step of mean sign $\eta$, $|\eta|<1$. The rates approach zero along a subsequence, separating these mixing states from finite-range positive-temperature Gibbs plateaus~\cite{BluhmCapel2021}.

For $0<\eta<1$ write $\omega_\pm$ for the states of biases $\pm\eta$. Spin reversal interchanges them and preserves all ordinary readings. Both have $M=0$, but $I=\pm j_*$ with $j_*=J\eta\sin\gamma/4$. Joining $\omega_+$ to $\omega_-$ and reversing their order gives opposite spin accumulations $\pm2j_*\tau$ inside a buffered detector window.

M5 gives two formal fans with the same incident means. Averaging the first join in $|X|<v\tau$, $v=6V/5$, over a positive time interval gives a stationary state $\omega_c$ with the same ordinary readings and spin pair $(m_*,0)$, $m_*=j_*/v$. Mixtures of $\omega_\pm$, $\omega_c$ and its spin flip fill the diamond
\begin{equation}
 |M|/m_*+|I|/j_*\le1 .
 \label{eq:M9}
\end{equation}
With incident currents $\pm j_*/8$ these four vertices allow two reflection-symmetric fans satisfying the ordinary comparisons, continuity, speed and entropy bounds. Each has four nonzero magnetization jumps at speeds $\pm u_0,\pm w$, with $u_0=v/4$ and either $w=5v/8$ or $3v/8$. The odd conservation law below excludes both realizations.

\section{An odd probe and its current}

Let $z=\tanh u\in(-1,1)$ and $r_z=\sqrt{1-z^2}$. On the auxiliary half-line $\ell^2(\ZZ_{\ge 0})$, let $N$ be the deficit number operator and $T_+$ the unilateral shift $T_+|j\rangle=|j+1\rangle$. On each two-dimensional deficit block $(|j,\uparrow\rangle,|j-1,\downarrow\rangle)$ ($j\ge 1$), define the carrier and its first derivative (fixing the isolated top $|0,\uparrow\rangle$; M3, Eq.~(M4))
\begin{equation}
\begin{aligned}
L_\delta&=\frac{\cosh u\,e^{i(j\gamma-\delta/2)U_z}}{\cosh(u+i\delta/2)}+O_j(\delta^2),\\
K&=-iL^*\dot L=-z n_\downarrow-\tfrac{r_z}{2}(T_+ S^+ + T_+^* S^-),
\end{aligned}
\label{eq:M4}
\end{equation}
where $U_z=r_z\sigma_x-z\sigma_z$, $L=L_0$, dots denote $\partial_\delta|_{\delta=0}$, primes denote $\partial_u$, and $n_\downarrow=1/2-S^z$. Two-site multiplication gives $i[h_j,L_{j+1}L_j]=c(L'_{j+1}L_j-L_{j+1}L'_j)$ and its label derivative on finite deficit vectors. The bounds on $L,L',K,K'$ extend both identities to the half-line; the Taylor remainder can depend on the block $j$.

Here and in the sweep formulas $a$ as a site index denotes the left anchor. For an open chain with sweep $W_{a,b}=L_b\cdots L_{a+1}$, define the defect Hamiltonian $H_b=H-h_b+L_{b+1}^*h_b L_{b+1}+icL_{b+1}^*L'_{b+1}$, swept charge $A_b=-iW_{a,b}^*\dot W_{a,b}$, and $C_b=\dot H_b$. The divergence yields $H_b W_{a,b}=W_{a,b}H_a$, and differentiating gives (Eq.~(M5))
\begin{equation}
\begin{aligned}
i[H_a,A_b]&=C_a-W_{a,b}^*C_b W_{a,b},\\
C_b&=-cK'_{b+1}+i[H_b,K_{b+1}]-i[h_{b+1},K_{b+1}].
\end{aligned}
\label{eq:M5}
\end{equation}
Writing $T_j=W_{a,j}^*T_+ W_{a,j}$ ($T_a=T_+$), adjacent rotations differ by $\gamma$, yielding the analytic recursion and prefix-dependent odd density-current pair (cut \emph{before} site $j$, Eq.~(M6)):
\begin{equation}
\begin{aligned}
T_j&=\Delta T_{j-1}+2iz\sin\gamma\,T_{j-1}S_j^z\\
   &\quad-i r_z\sin\gamma\,(S_j^-+T_{j-1}^2 S_j^+),\\
X_j&=T_{j-1}S_j^++T_{j-1}^*S_j^-,\\
R_j&=z S_j^z-\tfrac{r_z}{2}X_j,\\
B_j&=cz R_j-c S_j^z+z j_j^z+\frac{r_z}{2}i[h_j,X_j].
\end{aligned}
\label{eq:M6}
\end{equation}
Here $R_j$ is the swept $K_j+z/2$, and subtracting $c(1-z^2)/2$ from $-cK'_j$ calibrates the up-polarized vacuum to $(R,B)_{\rm up}=(z/2,c(z^2-1)/2)$. The fresh-bond commutator in $B_j$ is essential on correlated inputs. The recursion for $T_j$ is analytic in $T_+$. Its top matrix element extracts the constant Fourier mode. Equivalently, substitute $T_+=e^{-i\phi}$ and average over the uniform entrance phase \emph{after} the recursion, taking adjoints separately.

At scalar phase $\phi$, the sum of $R_j$ is diagonal in an adaptive sequential measurement basis: at each site, measure the Pauli spin along $(r_z\cos\phi,r_z\sin\phi,-z)$; upon outcome $\sigma=\pm 1$, record $-\sigma/2$ and advance $\phi\mapsto\phi+\sigma\gamma$. Histories are orthogonal at their first mismatch. Global spin flip about $x$ sends $\phi\mapsto\pi-\phi$ and $\sigma\mapsto-\sigma$, reversing $X_j$, $R_j$, and $B_j$. As $z\to\pm 1$, $(R_j,B_j)\to\pm(S_j^z,j_j^z)$ uniformly in prefix length.

The entire prefix enters each reading. A sublinear restart cost makes the integrated current accessible on a finite block even on entangled inputs.

\begin{proposition}[Sublinear restart and calibrated clock]
\label{prop:clock}
Fix the irrational angle. Let $S_n(\phi,z)$ be the operator on $n$ sites whose eigenvalues are the sign sums $\sum_{j=1}^n\sigma_j$ in the adaptive basis starting at phase $\phi$, and let $Q_I$ denote the phase-averaged restarted sum of $R_j$ on an interval $I$.
\begin{enumerate}
\item[(i)] With no Diophantine assumption on $\gamma/\pi$,
\begin{equation}
\Delta_n=\sup_{\phi,\psi,z}\|S_n(\phi,z)-S_n(\psi,z)\|=o(n).
\label{eq:M7}
\end{equation}
\item[(ii)] Fix a cut after site $b$, microscopic window $t>0$, $l=\lceil 3Vt\rceil$, and anchor $a<b-2l$. Retain $[b-l,b+l]$, pad sites $(b+l,b+3l]$ with up spins, let $\alpha_s$ be open physical evolution on $[b-l,b+3l]$ and $\alpha_s^{(a)}$ evolution under $H_a$, and write $\mathcal{P}$ for expectation over the padding. Setting
\begin{equation}
J_{b,t}=B_{\rm up}+t^{-1}\mathcal{P}\bigl[\alpha_t(Q_{(b,b+2l]})-Q_{(b,b+2l]}\bigr],
\label{eq:M8a}
\end{equation}
one has, uniformly on all input states,
\begin{equation}
\begin{gathered}
\Bigl\|t^{-1}\int_0^t \alpha_s^{(a)}(B_{b+1})\,ds-J_{b,t}\Bigr\|\\
\le \Delta_{2l}/t+O(t^{-1})+O\bigl(\mathrm{poly}(t)e^{-\nu t}\bigr).
\end{gathered}
\label{eq:M8b}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For (i) we combine three ingredients (M4). \emph{Order.} Compare histories starting from $\phi$ and $\phi+2\gamma$. Whenever the first partial sum exceeds the second by $2$, their next measurement axes coincide and any subsequent mismatch forces orthogonality; since the difference changes by $0$ or $\pm 2$, nonzero overlap requires final difference at most $2$. Integrating spectral projections yields $S_n(\phi,z)\le S_n(\phi+2\gamma,z)+2$.

\emph{Derivative.} For any $B>1$ let $g_B(N)$ have increment $\min(B,|\sin(j\gamma)|^{-1})/m_B$ at edge $j$, where $m_B$ is the circle mean of the numerator. By Eq.~\eqref{eq:M4}, each gate commutator with $g_B(N)$ has norm at most $1/m_B$. Uniform irrational rotation equidistribution gives oscillation $o_B(n)$ for $N-g_B(N)$ on every interval of length $2n$; decomposing the bandwidth-$n$ sweep $W_{a,a+n}$ into three block diagonals and taking $B\to\infty$ ($m_B\to\infty$) proves $\sup_z\|[N,W_{a,a+n}]\|=o(n)$. Consequently $\|[N,T_{a+j}]\|\le 1+2\|[N,W_{a,a+j}]\|$. Evaluating analytic powers on the unit circle via normalized unilateral phase waves gives $L_n=\sup_{z,\phi}\|\partial_\phi S_n\|=o(n^2)$.

\emph{Blocking.} For a convergent denominator $q_0$ of $\gamma/\pi$, the $q_0$ steps of $2\gamma$ form a $C/q_0$-net, giving $\Delta_n\le 2q_0+C L_n/q_0$. Choosing integers $b_{q_0}\to\infty$ slowly enough that $b_{q_0}\sup_{n\ge q_0} L_n/n^2\to 0$, the lengths $n_0=q_0 b_{q_0}$ satisfy $\Delta_{n_0}/n_0\to 0$. Since later blocks are direct sums over orthogonal earlier histories, rephasing every block of length $n_0$ gives $\Delta_n\le 2\lfloor n/n_0\rfloor\Delta_{n_0}+2n_0$; taking $n\to\infty$ and then $n_0\to\infty$ proves Eq.~\eqref{eq:M7}. By continuity and compactness, any fixed good block length remains good at nearby (including rational) angles.

For (ii), bilateral-shift dilation of analytic powers and their adjoints shows that replacing the swept sum by $Q_I$ costs at most $\Delta_{|I|}/2$ even prior to auxiliary expectation. Replacing the right tail beyond $b+l$ alters the cut at $b+1$ by an exponentially small Lieb--Robinson error summed over the left prefix. The fresh pair at $b+2l$ remains exponentially close to up-polarized, decoupling it from the prefix with at most square-root loss and reading $B_{\rm up}$ (zero fresh commutator). Integrating Eq.~\eqref{eq:M5} over $[0,t]$, restarting the intervening density sum on both time faces at cost $\Delta_{2l}/t$, and restricting the dynamics to $[b-l,b+3l]$ yields Eq.~\eqref{eq:M8b}.
\end{proof}

For the conditional comparison restore the bounded total derivative of Eq.~\eqref{eq:M5}. Differentiate the exact microscopic products first, then replace the blocks by their physical approximants. At fixed time window $t$ and density block size $L$ take the Euler limit, then $L\to\infty$ and finally $t\to\infty$. This permits the comparison of Ref.~\cite{WenCompanion2026}, D3--D6 and BC, C5--C8. Thus $\partial_\tau R(z)+\partial_X B(z)=0$ on the same paths.

One odd conservation law already excludes both four-vertex fans of Sec.~\ref{sec:ordinary}. Near $z=1$ the first Fourier moment of the relative azimuth gives $A=R(\omega_+)\ne0$ (M5). Labeling the odd pairs of the vertex states by $\pm(A,B)$ and $\pm(C,D_c)$, any mixture in Eq.~\eqref{eq:M9} has $(R,B_{\rm mix})=(M/m_*)(C,D_c)+(I/j_*)(A,B)$. Across a discontinuity of speed $s$ with $\Delta M\ne 0$ and $\Delta I=s\Delta M$, odd conservation $\Delta B_{\rm mix}=s\Delta R$ forces the quadratic relation
\begin{equation}
v D_c+(B-vC)s-A s^2=0,
\label{eq:M10}
\end{equation}
which cannot hold at all four distinct speeds $\pm u_0,\pm w$ of either fan, since $A\ne0$.

\section{Positive measures and the cut bound}

Write $\widehat f(k)=\int e^{-iku}f(u)\,du$ and $Q=k/2$. For each ordinary record of emitted length $r$ and signed residual $d_r=r\gamma-b_r\pi$ (the integer $b_r$ belongs to that record)~\cite{WenCompanion2026} (S2--S4), set $t_j=2j\gamma-d_r$ ($1\le j\le r$), with $|t|_{2\pi}$ denoting distance to $2\pi\ZZ$. Define the ordinary and signed rapidity pairs $\mathcal{D}=(\mathcal{D}^x,\mathcal{D}^t)$ and $\mathcal{Z}=(\mathcal{Z}^x,\mathcal{Z}^t)$ via (M6, Eq.~(M11))
\begin{equation}
\begin{aligned}
L(k)&=\frac{\pi Q}{\sinh(\pi Q)},\\
H_r(k)&=L(k)\sum_{j=1}^r\cosh\bigl((\pi-|t_j|_{2\pi})Q\bigr),\\
\widehat{\mathcal{D}}(k)&=\frac{1}{2}(1,-ick)L(k)
-\sum_r H_r(k)\widehat{(\rho_r,j_r)}(k),\\
\mathcal{Z}&=\frac{1}{2}\partial_u(R,B).
\end{aligned}
\label{eq:M11}
\end{equation}
Here $x,t$ label density and flux columns. For the sharp wall, let $Y$ be the Lipschitz spin potential on a path, $\partial_XY=M$, $-\partial_TY=I$, $Y(X,0)=-m|X|$. Define the integrated rightward transfer at \emph{every} cut by
\begin{equation}
 \Phi(X,T)=Y(X,0)-Y(X,T).
 \label{eq:potential}
\end{equation}
For almost every cut this is $\int_0^T I(X,\tau)\,d\tau$. Moving the microscopic cut by $k$ sites changes Eq.~\eqref{eq:transfer} by at most $|k|/\ell$ by spin continuity. Smear the cut over $\epsilon\ell$ sites, pass to the spacetime limit and then send $\epsilon\to0$ (M7). Along each subsequence yielding a path law, $\Phi_\ell\to\EE\Phi$; the pathwise bound below therefore implies Eq.~\eqref{eq:microbound}.

\begin{theorem}[Positive measures and pathwise transfer bound]
\label{thm:bound}
Fix $J>0$ and $0<\gamma<\pi/2$ with $\gamma/\pi\notin\QQ$.
\begin{enumerate}
\item[(i)] On paths almost everywhere and in translation- and time-invariant states, $\mathcal{D}^x\pm\mathcal{Z}^x$ are finite nonnegative Borel measures on $\RR$, their flux columns obey the propagation-cone domination
\begin{equation}
\begin{gathered}
|\mathcal{D}^t\pm\mathcal{Z}^t|\le V(\mathcal{D}^x\pm\mathcal{Z}^x),\\
\int\mathcal{D}=D,\qquad \int\mathcal{Z}=S,
\end{gathered}
\label{eq:M12}
\end{equation}
and both pairs satisfy continuity $\partial_\tau(\cdot)^x+\partial_X(\cdot)^t=0$.
\item[(ii)] For the sharp product wall~\eqref{eq:initial_wall}, push the measures forward to $z=\tanh u$. Then
\begin{equation}
\begin{gathered}
\mathcal{D}=\tfrac{m}{2}(1,az)\,dz,\quad
\mathcal{Z}=\tfrac{m}{2}(2P-1,\jmath)\,dz,\\
0\le P\le 1,\qquad |az\pm\jmath|\le V\bigl(1\pm(2P-1)\bigr).
\end{gathered}
\label{eq:M21}
\end{equation}
Pathwise, simultaneously for all $X\in\RR$ and $T>0$,
\begin{equation}
\Phi(X,T)\ge\Phi_*(X,T)
=\frac{maT}{2}\Bigl(1-\frac{|X|}{aT}\Bigr)_+^2,
\label{eq:M22a}
\end{equation}
with exact nonnegative excess against $P_*(X,z,T)=\one_{X<azT}$. Suppressing $z,T$ in $P$, we have
\begin{equation}
\begin{aligned}
\Phi-\Phi_*&=m\int_{azT\le X}\!dz\int_X^\infty P(y)\,dy\\
&\quad+m\int_{azT>X}\!dz\int_{-\infty}^X[1-P(y)]\,dy.
\end{aligned}
\label{eq:M22b}
\end{equation}
In particular, $\Phi(0,T)\ge\frac{1}{2}mJ\sin\gamma\,T$. Equality $\Phi=\Phi_*$ at every cut on slice $T$ holds if and only if $P=P_*$ a.e.\ at time $T$; equality throughout spacetime forces $\jmath=az(2P_*-1)$, giving $M_*=-mv$ and $I_*=cm(1-v^2)$ with $v(X,T)=\clip(X/(aT),-1,1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), take a reduced rational angle $\gamma=l\pi/b$ in a \emph{static density identity} (M6). Put $\alpha=\pi/b$, $a_y(u)=\sin y/[\pi(\cosh 2u+\cos y)]$ and $\widehat\kappa_\alpha(k)=\alpha Q/\sinh(\alpha Q)$. The record construction ends at two parents $A,B$ of opposite residuals $\mp e\alpha$, $e=\pm1$, which share one available density $g_*$. At zero label the rotation blocks in Eq.~\eqref{eq:M4} split at multiples of $b$. Matching the first block identifies the adaptive sum with the centered label derivative of the terminal sweep. Interpolating between the two terminal projections~\cite{WenCompanion2026} (BP, P4--P6, P13; S2, Eq.~(S5)) gives
\begin{equation}
\mathcal{Z}^x=\frac{b}{2}\kappa_\alpha*(g_*-\rho_A-\rho_B),
\label{eq:M13}
\end{equation}
using $b\widehat\kappa_\alpha\widehat a_\alpha=L$. Expanding the common terminal slot $g_*$ via the $2\pi$-periodic function $f(t)=\sinh((\pi-t)Q)/\sinh(\pi Q)$ ($0<t<2\pi$, $f(0)=0$) and $F_r(t)=\sum_{j=1}^r f(t-t_j)$, one finds no jump on $[-\alpha,\alpha]$ for a strict earlier column. Each terminal column loses one half-jump at its own endpoint. Multiplying $F_r(-\alpha)-F_r(\alpha)$ by $\frac{1}{2}b\widehat\kappa_\alpha$ yields $H_r$ on strict columns and $H_r-\frac{1}{2}b\widehat\kappa_\alpha$ on the two terminals, cancelling $\rho_A+\rho_B$ in Eq.~\eqref{eq:M13} identically before any cutoff (Eq.~(M14)):
\begin{equation}
\widehat{\mathcal{Z}^x}(k)=\frac{L(k)}{2}-\sum_{\rm all} H_r(k)\widehat\rho_r(k).
\label{eq:M14}
\end{equation}

Now fix the spatial state and approach the target irrational angle $\gamma$. Each strict record prefix converges by fixed-record continuity~\cite{WenCompanion2026} (S2--S4; BO, O5 and O11--O12), and $R$ converges by good-block continuity in Proposition~\ref{prop:clock}. As $r\to\infty$ and the angle approaches $\gamma$, uniform equidistribution of $t_j\bmod 2\pi$ and the unit circle mean of $L(k)\cosh((\pi-|t|_{2\pi})Q)$ yield $H_r(k)/r\to 1$ uniformly on compact $k$-sets. Subtracting a growing strict prefix from Eq.~\eqref{eq:M14} leaves a residual differing in Schwartz tests from a nonnegative sum $\sum r\rho_r$ by a vanishing error (controlled by the uniform rational length bound). Exhausting the prefix gives $\mathcal{D}^x-\mathcal{Z}^x\ge 0$; global spin flip at the target angle gives $\mathcal{D}^x+\mathcal{Z}^x\ge 0$.

To calibrate fluxes \emph{at the target Hamiltonian}, fix a sign and write $W=\mathcal D\pm\mathcal Z$. Join a stationary homogeneous state in both orders to the polarized vacuum annihilating $W$. For example $(R,B)_{\rm up}=(z/2,c(z^2-1)/2)$ gives $\mathcal D=\mathcal Z$ there. Average over $(-Vt,Vt]$ at microscopic time $t$ beyond the two propagation fronts. By integrated continuity and Proposition~\ref{prop:clock}, the two limiting output densities are $(W^x+W^t/V)/2$ and $(W^x-W^t/V)/2$. Positivity of both proves the cone bound. The masses follow from $H_r(0)=r$ and the uniform endpoint limits in Eq.~\eqref{eq:M6}. Positivity requires no mutual singularity.

For (ii), both reservoirs share the constant ordinary solution $D=(m,0)$ and saturate $d=|M|=m$ in Eq.~\eqref{eq:M12}. Tracing Eq.~\eqref{eq:M6} in the products gives $(R,B)=\pm(mz,-cm(1-z^2))$, fixing $\mathcal{D}=\frac{m}{2}(1,az)\,dz$ everywhere and forcing Eq.~\eqref{eq:M21}. The density $P$ has flux $\frac{1}{2}(az+\jmath)$ equal to $az$ on the far left and $0$ on the far right; integrating continuity between far cuts gives the exact net displacement $\int_{\RR}(P(X,z,T)-\one_{X<0})\,dX=azT$ for a.e.\ $z\in(-1,1)$. The step $P_*=\one_{X<azT}$ has the same displacement. If $azT\le X$ its mass to the right of $X$ is zero. Otherwise the surplus on the right equals the deficit on the left, where $P_*=1$. Thus $P_*$ minimizes the right mass for every cut simultaneously. Since $M=m\int_{-1}^1 (P-1/2)\,dz$, the change of right spin gives Eq.~\eqref{eq:M22b}. The sorted transfer is
\begin{equation*}
 m\int_{-1}^1\big[(azT-X)_+-(-X)_+\big]dz=\Phi_*(X,T).
\end{equation*}
Pass positivity to the weak density traces, then extend from a countable dense set of cuts and times by continuity of the potentials. The equality characterization follows directly from the nonnegative integrands in Eq.~\eqref{eq:M22b} and continuity $\partial_X(\jmath-az(2P_*-1))=0$ with the far currents fixed.
\end{proof}

\begin{remark}[Other walls and excess transfer]
For one saturated sign change, $M^0=d^0$ to the left and $M^0=-d^0$ to the right, M7 gives a total-variation bound even for different ordinary spectra. For the single-crossing thermal walls of M8--M9, at fixed $T>0$ and any $\epsilon>0$, sufficiently small widths and biases held fixed in the Euler limit give $\Phi(0,T)\ge mcT-\epsilon$.

For the sharp step, the inequalities alone allow excess. For $V>a+\epsilon$, set $v_\pm=az\pm\epsilon$, $P_\pm=\one_{X<v_\pm T}$, $P=(P_++P_-)/2$ and $\jmath=v_+P_++v_-P_--az$. These fields satisfy continuity and Eq.~\eqref{eq:M21}, with $\Phi(0,T)>\Phi_*(0,T)$. Their microscopic realization is open.
\end{remark}

\section{Adaptive ensemble and dipole criterion}

For $v\in[-1,1]$, prepare spins in the adaptive basis of Eq.~\eqref{eq:M6} (M10). Draw a uniform initial azimuth $\phi_1\in[0,2\pi)$ and independent signs $\sigma_j\in\{\pm 1\}$ of mean $2m$, with distribution $\pi_m(\sigma)=e^{h\sigma/2}/(2\cosh(h/2))$. Prepare the product state whose site-$j$ Bloch vector is $\sigma_j(r_v\cos\phi_j,r_v\sin\phi_j,-v)$ with phase update $\phi_{j+1}=\phi_j+\sigma_j\gamma$, and average over $\phi_1$ and $\{\sigma_j\}$. Denote the resulting infinite-chain state by $\Omega_{m,v}$. In contrast with the equatorial walk of Sec.~\ref{sec:ordinary}, even at $v=0$, the transverse spin carries the prepared sign $\sigma_j$.

\begin{proposition}[Stationary adaptive family $\Omega_{m,v}$]
\label{prop:omega}
At irrational $\gamma/\pi$, $0<m<1/2$ and $v\in[-1,1]$:
\begin{enumerate}
\item[(i)] $\Omega_{m,v}$ is translation-invariant, axial, mixing, and stationary under $H$, with specific entropy $s_m=H_2(1/2+m)$ in nats and local averages (Eq.~(M23))
\begin{equation}
M=-mv,\quad I=cm(1-v^2),\quad \langle h_j\rangle=J\Delta m^2.
\label{eq:M23}
\end{equation}
\item[(ii)] Its ordinary real-carrier spectrum matches the product reservoirs ($D=(m,0)$), and its odd probe obeys (M24), with weak derivatives in $z$:
\begin{equation}
\begin{aligned}
R(z)&=m(|z-v|-1),\quad B(z)=cm(z+v)|z-v|,\\
\partial_z R&=m\sgn(z-v),\quad \partial_z B=2cz\,\partial_z R.
\end{aligned}
\label{eq:M24}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Histories are orthogonal at their first mismatch. Phase averaging pinches at most $n+1$ sectors, leaving the sign entropy rate unchanged. Harmonic contraction gives mixing and the two-site average gives Eq.~\eqref{eq:M23}. For stationarity, put $\beta=h/2=\artanh(2m)$, $U=\artanh v$ for $|v|<1$, and $w_k=\beta+ik\gamma$. Propagating $e^{-ik\phi}$ across one site yields a Fourier vertex with diagonal entries $\cosh(U\mp w_k)/(2\cosh\beta\cosh U)$ and $S^\pm$ transitions $k\mapsto k\pm 1$ with coefficients $\sinh w_{k\pm 1}/(2\cosh\beta\cosh U)$. By the ladder identity $\sinh w_k(\sinh w_{k+1}-\sinh w_{k-1})=i\sin\gamma\sinh(2w_k)$, these vertices satisfy the two-site divergence following Eq.~\eqref{eq:M4} with derivative in $U$. Telescoping leaves end derivatives that vanish upon tracing the boundary spins because the normalized trace on harmonic zero is identically unity; endpoints $v=\pm 1$ follow by continuity.

Probing $\Omega_{m,v}$ at parameter $z$, let $\theta$ be the difference of preparation and probe azimuths. Conditioned on $\sigma$, a measurement mismatch occurs with probability $g(\theta)=(1-zv-r_z r_v\cos\theta)/2$, shifting $\theta\mapsto\theta+2\sigma\gamma$. In any Ces\`aro limit $\mu$, the measure $g\,d\mu$ is invariant under the biased rotation; irrationality kills all nonzero harmonics, giving mismatch rate $|z-v|/2$ for $z\ne v$. For $z=v$ the rate is zero by concentration at phase difference zero in the interior and by polarization at the endpoints. In all cases $r_z r_v\langle\cos\theta\rangle=1-zv-|z-v|$. Evaluating $\langle i[h_j,X_j]\rangle=-2cmv r_v\langle\cos\theta\rangle$ in Eq.~\eqref{eq:M6} and identifying the constant via prefix conditioning and dilation at fixed window, followed by the large-window limit in Eq.~\eqref{eq:M8b}, proves Eq.~\eqref{eq:M24}. The proof of Theorem~\ref{thm:sharpness} identifies the ordinary spectrum.
\end{proof}

At $v(X,T)=\clip(X/(aT),-1,1)$, $\Omega_{m,v(X,T)}$ saturates the equality ramp $P_*$ in Theorem~\ref{thm:bound}. A single spin dipole controls the interval state in spatial mean. Fix $T>0$ and a smooth compact function $\chi$ equal to $X$ on a strict enlargement of the change cone $[-VT,VT]$, and set (M27a)
\begin{equation}
\begin{aligned}
 A_\ell(T)&=\ell^{-1}\sum_x\chi(x/\ell)[\Gamma_T(S_x^z)-\Gamma_0(S_x^z)],\\
 A_*(T)&=ma^2T^2/3 ,
\end{aligned}
\label{eq:dipole}
\end{equation}
where $\Gamma_T$ is the evolved microscopic state at time $\ell T$ and $\Gamma_T^{x,D_0}$ is its restriction to a shifted finite interval $x+D_0$, recentered on $D_0$. Write
\begin{equation}
 E_\ell(W,T)=\frac1\ell\sum_{x/\ell\in W}
 \left\|\Gamma_T^{x,D_0}-\left.\Omega_{m,v(x/\ell,T)}\right|_{D_0}\right\|_1^2
 \label{eq:mean}
\end{equation}
for the spatial mean with the trace norm \emph{inside} the sum. A prescribed center is a different observation~\cite{WenCompanion2026} (C11 and BA, A1, A15).

\begin{theorem}[Distance-weighted dipole criterion]
\label{thm:dipole}
Fix the angle, $m$ and $T>0$.
\begin{enumerate}
\item[(i)] Along any subsequence yielding an Euler path law, $A_\ell(T)-A_*(T)\to\EE\mathcal{A}(T)\ge 0$, where pathwise (Eq.~(M27b))
\begin{equation}
\begin{aligned}
\mathcal{A}(T)&=\int_{\RR}(\Phi-\Phi_*)\,dX\\
&=m\int_{-1}^1\!\!dz\int_{\RR}|X-azT|\,|P-P_*|\,dX.
\end{aligned}
\label{eq:M27b}
\end{equation}
\item[(ii)] For every finite interval $D_0\subset\ZZ$ and compact window $W\subset\RR$, there exists $C_{D_0}<\infty$ such that (Eq.~(M27c))
\begin{equation}
\limsup_{\rm Euler}E_\ell(W,T)\le C_{D_0}h\sqrt{8m\,\limsup_{\rm Euler}(A_\ell-A_*)} .
\label{eq:M27c}
\end{equation}
Thus $A_\ell(T)\to A_*(T)$ if and only if $E_\ell(W,T)\to0$ for all fixed $D_0,W$. This holds also on any subsequence.
\item[(iii)] Pathwise, the excess admits the exact spacetime representation (Eq.~(M27d))
\begin{equation}
\mathcal{A}(T)=\int_0^T\!d\tau\int_{\RR}dX
\left[I+c\int_{-1}^1 R(z)\,dz\right].
\label{eq:M27d}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Since $M_T-M_0=-\partial_X\Phi$ and $\Phi$ vanishes outside the cone, integrating by parts gives $\int X(M_T-M_0)\,dX=\int\Phi\,dX$; since $\int\Phi_*\,dX=A_*(T)$, Fubini's theorem on Eq.~\eqref{eq:M22b} yields Eq.~\eqref{eq:M27b}.

For (ii) (M11), take a macroscopic window enclosing the cone and strict propagation margins. Since the disconnected product halves are stationary and truncating the propagated junction unitary inside the window incurs exponentially small trace error, the window entropy at time $\ell T$ is at least its length times $s_m$, up to $o(\ell)$. Partition the window into macroscopic cells $i$ of $n_i$ sites, choose trial parameters $v_i$, let $U_i$ be the adaptive-basis unitary from sign bits with fresh phase $\phi$, and let $\xi_i$ be the physical marginal on cell $i$. Because $\ln\pi_m^{\otimes n_i}$ is linear in the sign sum, subadditivity and phase averaging bound the total relative entropy $\mathcal C$ by the probe sums $Q_i(v_i)$ of Proposition~\ref{prop:clock} (M25):
\begin{equation}
\begin{aligned}
\mathcal C&=\sum_i\EE_\phi D_{\rm rel}\bigl(U_i^*\xi_i U_i\Vert\pi_m^{\otimes n_i}\bigr)\\
 &\le h\sum_i\bigl[m n_i+\langle Q_i(v_i)\rangle\bigr]+o(\ell).
\end{aligned}
\label{eq:M25}
\end{equation}
Now consider a neutral observable on a fixed interval $D_0$ inside cell $i$. Implementing the controlled adaptive rotations from right to left, earlier sign bits induce a single common axial rotation on all remaining physical sites, cancelling on every neutral word and removing the starting phase. Thus the inverse conjugation acts only on $D_0$ and its right suffix $E$. Writing $\eta=U_i^*\xi_i U_i$ and $\pi_F=\pi_m^{\otimes|F|}$, replacing $\eta_{D_0 E}$ by $\pi_{D_0}\otimes\eta_E$ recovers the exact marginal $\Omega_{m,v_i}|_{D_0}$ for \emph{any} suffix state $\eta_E$. Writing $d_F=D_{\rm rel}(\eta_F\Vert\pi_F)$, the identity (M26)
\begin{equation}
D_{\rm rel}(\eta_{D_0 E}\Vert\pi_{D_0}\otimes\eta_E)=d_{D_0 E}-d_E
\label{eq:M26}
\end{equation}
telescopes over tilings and finitely many offsets inside each cell. Applying Pinsker's inequality on a finite neutral matrix basis (charged entries vanish by axial invariance) bounds the sum of squared trace distances by $C_{D_0}$ times the right-hand side of Eq.~\eqref{eq:M25}.

On slice $T$, $R(\pm 1)=\pm M$ and Eq.~\eqref{eq:M21} give
\begin{equation}
m+R(v)=m\left[\int_{-1}^v P\,dz+\int_v^1(1-P)\,dz\right].
\end{equation}
Write its spatial integral as $2m\int_{-1}^1 l_z\,dz$ with $l_z=\int_{azT}^\infty P\,dX=\int_{-\infty}^{azT}(1-P)\,dX$. Filling the intervals nearest $azT$ first yields $\mathcal{A}(T)\ge m\int_{-1}^1 l_z^2\,dz$, whence Cauchy--Schwarz gives $2m\int_{-1}^1 l_z\,dz\le\sqrt{8m\mathcal{A}(T)}$. Evaluating Eq.~\eqref{eq:M25} via Proposition~\ref{prop:clock}, refining the cells (using $m$-Lipschitz continuity of $R$ in $z$ and continuity of $\Omega_{m,v}|_{D_0}$ in $v$), ignoring the $o(\ell)$ blocks meeting cell boundaries, and applying Jensen's inequality over paths yields Eq.~\eqref{eq:M27c}. Necessity follows from testing $S_x^z$ on the cone.

For (iii), the far currents $B=\mp cm(1-z^2)$ fix the integrated change of the odd density:
\begin{equation*}
 \int_{\RR}[R(z,X,\tau)-R(z,X,0)]\,dX=-2cm(1-z^2)\tau .
\end{equation*} Since $R(z,X,0)=\pm mz$ integrates to zero in $z$, integrating over $z\in[-1,1]$ and $\tau\in[0,T]$ and multiplying by $c$ yields $-4mc^2 T^2/3=-A_*(T)$, proving Eq.~\eqref{eq:M27d}.
\end{proof}

One sufficient condition for equality would be the following supporting-plane inequality on the actual unconditioned spacetime states of the wall (M28):
\begin{equation}
I-2c\lambda M\le cm(1+\lambda^2),
\qquad -1\le\lambda\le 1.
\label{eq:M28}
\end{equation}
Indeed, mollify the mean potential $\EE Y$ of Eq.~\eqref{eq:potential} in the interior and integrate the inequality along rays of fixed speed $2c\lambda$. The initial trace $-m|X|$ gives
\begin{equation*}
 \EE\Phi(X,T)\le m|X-2c\lambda T|-m|X|+cmT(1+\lambda^2).
\end{equation*}
Only now set $\lambda=v(X,T)$ to obtain $\EE\Phi\le\Phi_*$. Pathwise nonnegativity of the excess would force equality and hence matrix convergence. Equation~\eqref{eq:M28} remains unproved on the wall. We next show why the ordinary means alone cannot imply it.

\section{Which mixtures can occur?}
\subsection{Identical means and a larger current}

Call an infinite-chain state $\omega$ a \emph{stationary comparison state} if it is invariant under spatial translation, physical time evolution, and axial rotation, and both the specific density and the absolute current of every ordinary real record agree with the product reservoirs~\eqref{eq:initial_wall}. At $\lambda=0$, extending Eq.~\eqref{eq:M28} to this entire class would assert $I(\omega)\le cm$.

\begin{theorem}[Stationary counterexample]
\label{thm:counterexample}
For every $J>0$, $0<\gamma<\pi/2$ with $\gamma/\pi\notin\QQ$, and $0<m<1/2$, there exists a stationary comparison state $\omega$ on the infinite XXZ chain with $M(\omega)=0$ and spin current $I(\omega)>cm$.
\end{theorem}

\begin{proof}
We construct $\omega$ by symmetrizing a local limit of three-component mixtures along reduced rational angles $\gamma_b=l\pi/b\to\gamma$ (Z). First, each fixed regular gate has a density and an absolute current continuous in the stationary state and angle (Z.1). For the density, tile the interval using the uniform join bound~\cite{WenCompanion2026} (BP, P4). For the current, replication and vacuum resets combined with locality~\cite{NSY2019} give a cut operator $F(t)$ of radius $O(1+t)$, continuous at fixed time, with $|J_Q(\omega)-\omega(F(t))/t|\le C/t$ uniformly in a neighborhood of that gate.

Second (Z.3), along $\gamma_b\to\gamma$ both terminal parent dimensions $A,B$ diverge. In rational formulas $\gamma,c$ refer to the parameters of that chain. Set $p=\frac{1}{2}-m$, $s=p/(1-p)=e^{-h}$, $F_n=s(1-s^{n-1})/[(1+s)(1-s^n)]$, $\theta=F_2=p(1-p)$, and $q=1-\theta$. In the base positive-polarization product~\cite{WenCompanion2026} (BO, O5 and O13; BP, P13), the first available density and flux are $g=a_{\pi-\gamma}-F_3 a_{\pi-3\gamma}$ and $w=-c g'$, while the terminal slot satisfies $g_*^0=\Lambda_b a_\alpha$ ($\alpha=\pi/b$, $\Lambda_b=1-F_A-F_B>2m$) with $\eta=1-\theta_A-\theta_B=2m/\Lambda_b$. The negative product reverses $\eta$ while keeping $\theta_A-\theta_B$ unchanged. Write $P_r=(\rho_r,j_r)$ and $G_r=(g_r,w_r)$ for occupied and available rows, indexed here by \emph{emission order}. The filling $\theta_r$ obeys $P_r=\theta_r G_r$ in each list. Keep higher fillings at their base values for either choice of sign. For the first row use a source $(f,h_f)=P_1-\theta G_1$ with $h_f=f w_1/g_1$. Elimination from the right gives an exact response in both columns:
\begin{equation}
\begin{aligned}
G_1&=(g,w)-K_0*(f,h_f),\\
K_0&=\frac{(1-F_3)a_{\pi-2\gamma}-F_3 a_{\pi-4\gamma}}{q},\\
G_r&=G_r^0-q^{-1}(D_\gamma g_r^0)*(f,h_f)\quad(r>1),
\end{aligned}
\label{eq:Z_response}
\end{equation}
including the terminal slot $*$. Here $D_\gamma$ has Fourier multiplier $2\cosh(\gamma k/2)$ and $K_0(0)>0$.

Third (Z.4), $V_1=-cg'/g$ has a nondegenerate maximum $H$ above $2c$ and all later speeds. A regular level just below $H$ has two crossings $u_-<u_+$. A temporary faster patch separates their speeds through the unequal responses in Eq.~\eqref{eq:Z_response}. Successive speed cuts retain the change near $u_-$, drop its companion near $u_+$ and erase the patch. This realizes any sufficiently small bounded first-filling perturbation in a fixed interval $D$ on the increasing branch for either terminal sign.

The physical step in each cut is to assemble independent long blocks of the two input states and evolve the join. At ray $\xi$ choose the left filling for $w_r-\xi g_r>0$ and the right one for $w_r-\xi g_r<0$, using the \emph{output} slots. The anchored occupation primitive is a function of its slot primitive, and the finite record recurrence is a contraction after sufficiently many iterations. This fixes the two columns. At a ray with null ties or agreement there, shrinking spacetime wedges give a stationary state realizing the choice (Z.2).

Fourth (Z.5), pick two distinct points $u_1,u_2\in D$ with $K_0(u_1-u_2)>0$ and $V_1^\circ=V_1(u_1)\ne V_2^\circ=V_1(u_2)$, and choose orthonormal zero-mean vectors $e_1,e_2\in\RR^3$ under the inner product $x\cdot y=\overline{xy}$, with the bar denoting the arithmetic mean. On two disjoint windows $u_1+\delta t$, $u_2+\delta t$ ($0\le t\le 1$) inside $D$, set
\begin{equation}
\begin{aligned}
f(u_1+\delta t)&=\epsilon\bigl[e_1+\varphi_1(t)e_2\bigr],\\
f(u_2+\delta t)&=\epsilon\bigl[e_2+\varphi_2(t)e_1\bigr],
\end{aligned}
\label{eq:Z_windows}
\end{equation}
with $\int_0^1\varphi_2(t)\,dt=0$, and $f=0$ elsewhere. Write $h_i$ for the three components of the flux source $h_f$. For small $\epsilon,\delta>0$, solving $(g-K_0*f)h_f=f(w-K_0*h_f)$ componentwise gives $g\overline{h_f}=\epsilon^2\delta\,\mathcal{E}$. Evenness of $K_0$ gives zero total integral of the two entries of $\mathcal E$. At $\epsilon=\delta=0$ the map to this subspace is invertible: $(\varphi_1,\varphi_2)\mapsto\kappa(\varphi_1,-\varphi_2-\int_0^1\varphi_1)$ with $\kappa=K_0(u_1-u_2)(V_1^\circ-V_2^\circ)\ne 0$. Contraction yields a solution with $\overline{f}=0$ and exact pointwise $\overline{h_f}=0$ uniformly for rational angles close to $\gamma$. Linearity in $(G_r,P_r)$ and the terminal difference~\cite{WenCompanion2026} (BO, O5--O6) restores both ordinary columns on averaging.

Fifth (Z.6), within each component $i\in\{1,2,3\}$ paste its positive- and negative-terminal-sign realizations at speed zero (leaving all ordinary lists unchanged), sorting the terminal sign to $\eta\sgn(w_{*,i})$ \emph{before} taking the three-component average $\omega_b$. Writing $p_b=b a_{\pi/b}\to p_\infty(u)=(\cosh 2u+1)^{-1}=\frac{1}{2}\sech^2 u$ and $K_\gamma(u)=D_\gamma p_\infty(u)=2(1+\cos\gamma\cosh 2u)/(\cosh 2u+\cos\gamma)^2$, define $\mathcal J_i=-c p_\infty'-q^{-1}K_\gamma*h_i$. The spin current of $\omega_b$ converges to $I$ with
\begin{equation}
I-cm=m\int_{\RR}\left[\frac13\sum_{i=1}^3|\mathcal J_i|-c|p_\infty'|\right]du>0.
\label{eq:Z_excess}
\end{equation}
Indeed $\int|p_\infty'|=1$, the integrand is nonnegative by $\overline{h_f}=0$, and at $u=0$ we have $p_\infty'(0)=0$ while $(K_\gamma*h_f)(0)/(\epsilon\delta)\to K_\gamma(u_1)V_1^\circ e_1+K_\gamma(u_2)V_2^\circ e_2\ne 0$, giving a strict gain independent of $b$. Extracting a locally convergent subsequence $\omega_b\to\omega$ on the infinite spin algebra yields a stationary state at the target angle (by finite-time locality~\cite{NSY2019}) with all ordinary densities and absolute currents equal to the product reservoirs (Z.1) and $I(\omega)>cm$. Finally, averaging $\omega$ with its image under complex conjugation in the $S^z$ basis followed by global spin flip about $x$ preserves $I$ and the common product readings (Ref.~\cite{WenCompanion2026}, BO, O12) while setting $M=0$.
\end{proof}

\subsection{Why the wall excludes this mixture}
Imposing only the \emph{means} of ordinary rows discards a nonlinear two-probe identity. Let $\pi_\omega$ be the joint space-time central (ergodic) decomposition of a stationary state $\omega$. For two probes $A,B$ with density-current pairs $Y_A,Y_B$, define the affine area functional (Y, Eq.~(A.1))
\begin{equation}
L_{AB}(\omega)=\int\bigl[Y_A(\nu),Y_B(\nu)\bigr]\,d\pi_\omega(\nu).
\label{eq:A1}
\end{equation}

\begin{theorem}[Two-probe exclusion]
\label{thm:obstruction}
For the wall of Eq.~\eqref{eq:initial_wall}:
\begin{enumerate}
\item[(i)] For two measured probes, almost every conditional wall cell satisfies $L_{AB}(\omega)=[Y_A(\omega),Y_B(\omega)]$; when one or both probes are ordinary, the identity survives removal of the conditioning. For persisting strict probes, $L_{AB}$ is continuous under joint local convergence of stationary states and angle, and the identity holds within each separately pasted list of the construction.
\item[(ii)] Let $(f_i,h_i)=P_{1,i}-\theta G_{1,i}$ be a mixture of first-row perturbations with jointly measurable data, $\overline{f_i}=\overline{h_i}=0$ on an interval, uniformly bounded $f_i$, and $h_i=f_i V_i$ with uniformly Lipschitz $V_i$. If the two-ordinary-probe identity holds both within each component and for the mixture, then (Eq.~(A.2))
\begin{equation}
\begin{aligned}
\overline{f_i(u)f_i(u')[V_i(u')-V_i(u)]}&=0\quad\text{a.e.},\\
\overline{f_i(u)^2 V_i'(u)}&=0\quad\text{a.e.}
\end{aligned}
\label{eq:A2}
\end{equation}
A common strict sign of the component slopes forces $f_i=0$ almost everywhere in the joint law. Thus the wall excludes the mixture of Theorem~\ref{thm:counterexample} at almost every spacetime point.
\end{enumerate}
\end{theorem}

\begin{proof}
Part (i) follows from the conditional ordered comparison and separation identity of Ref.~\cite{WenCompanion2026} (Supplemental Material, D4--D6; BC, C5--C8, Eqs.~(C7)--(C8) and (C14)--(C15)): using exact pairs at common averaging time $t_0$ and anchor, spatial telescoping of Jordan-product block averages bounds the change between lengths $n,n'$ by $C[(1+t_0)(1/n+1/n')+1/t_0]$, proving affinity and joint continuity in state and angle (Y.1). In each pasting, the two columns are continuous at the selected ray. Shrinking the wedge therefore gives the determinant of those columns. Joint continuity passes the identity through the subsequent local and angular limits, separately for each list. On the wall an ordinary row is deterministic, so the comparison survives removal of conditioning. For first-species probes, first cut off the frequency in the inverse, then approximate rapidity bumps in $L^1$ by the component bounds~\cite{WenCompanion2026} (BO, Eq.~(O11)).

For (ii), testing two rapidities $u,u'$ with $\overline{f_i}=\overline{h_i}=0$ makes the outer determinant $[Y_A(\omega),Y_B(\omega)]$ vanish while Eq.~\eqref{eq:A1} yields the first identity in Eq.~\eqref{eq:A2}. Setting $u'=u+r$, dividing by $r$, and sending $r\to 0$ through good shifts using local $L^1$ translation continuity and dominated convergence yields $\overline{f_i(u)^2 V_i'(u)}=0$ a.e.

For the two-window construction~\eqref{eq:Z_windows}, the perturbed component velocities $V_i=(w-K_0*h_i)/(g-K_0*f_i)$ differ from the unperturbed first velocity $V^0=w/g$ by $O(\epsilon\delta)$ in $C^1$ on the increasing window $u_1+\delta t$. The slopes are strictly positive in every component. Explicitly, testing the first and last quarters of that window produces inner area $\epsilon^2[1+\varphi_1(t)\varphi_1(t')][V^0(u')-V^0(u)]+O(\epsilon^3\delta)>0$; further symmetrization with the spin-flipped time reverse halves this positive discrepancy on disjoint reflected supports, violating Eq.~\eqref{eq:A2}.
\end{proof}

\subsection{The remaining mixed area}
The preceding test uses two ordinary probes. The dipole excess instead couples an ordinary probe to an odd one (Y.3). Partition $[-1,1]$ into positive-length disjoint bins $E\in\mathcal{P}$ of mesh $\delta_{\mathcal{P}}$ and midpoints $z_E$, and define
\begin{equation}
H_{\mathcal{P}}=\frac{2}{m}\sum_{E\in\mathcal{P}}\frac{1}{|E|}
\int\bigl[\mathcal{D}_\nu(E),\mathcal{Z}_\nu(E)\bigr]\,d\pi_\omega(\nu).
\label{eq:mixed_area_def}
\end{equation}
At fixed bins, move the determinant outside the component integral by the mixed comparison in Theorem~\ref{thm:obstruction}(i). Start with smooth tests and compact frequency cutoffs. To pass to bin indicators use the cone domination in Eq.~\eqref{eq:M12}: the mean $\mathcal D^x=m\,dz/2$ gives zero mass to the finitely many prescribed endpoints. The approximation allows atoms elsewhere in individual components. Substitution of Eq.~\eqref{eq:M21} yields (A.3)
\begin{equation}
\begin{gathered}
H_{\mathcal{P}}=\sum_{E\in\mathcal{P}}\bigl(\mathcal{Z}^t(E)-2c z_E\mathcal{Z}^x(E)\bigr),\\
\Bigl|H_{\mathcal{P}}-I-c\int_{-1}^1 R(z)\,dz\Bigr|\le cm\,\delta_{\mathcal{P}},
\end{gathered}
\label{eq:mixed_area}
\end{equation}
using $2\,d\mathcal{Z}^x=dR$ and $[zR]_{-1}^1=R(1)+R(-1)=0$. Integrating Eq.~\eqref{eq:mixed_area} over a finite spacetime slab enclosing the change cone and letting $\delta_{\mathcal{P}}\to 0$ recovers precisely the dipole excess $\mathcal{A}(T)$ of Eq.~\eqref{eq:M27d}. The missing upper bound at time $T$ is therefore
\begin{equation}
 \limsup_{\delta_{\mathcal P}\to0}\EE\int_0^T\!d\tau\int_{\RR}H_{\mathcal P}\,dX\le0
 \label{eq:missing}
\end{equation}
for every subsequential wall law. The component average in Eq.~\eqref{eq:mixed_area_def} precedes the mesh limit.

\section{Where the bound is attained}

Two orders of limits attain the bound and the spatial-mean matrix prediction (M12).

\begin{theorem}[Two limits]
\label{thm:sharpness}
Fix $J>0$ and $0<m<1/2$.
\begin{enumerate}
\item[(i)] At any reduced rational angle $\gamma=l\pi/b\in(0,\pi/2)$ ($\alpha=\pi/b$), the sharp product wall~\eqref{eq:initial_wall} has a constant ordinary solution and the following weak profiles ($\zeta=X/T$, $|\zeta|<a$; Eq.~(M29))
\begin{equation}
\begin{aligned}
M_b(\zeta)&=-\frac{m}{\alpha}\arcsin\!\Bigl(\frac{\zeta\sin\alpha}{a}\Bigr),\\
I_b(\zeta)&=\frac{ma}{\alpha\sin\alpha}\left(\sqrt{1-\frac{\zeta^2\sin^2\alpha}{a^2}}-\cos\alpha\right),
\end{aligned}
\label{eq:M29}
\end{equation}
with reservoir values outside $|\zeta|<a$. For every finite interval $D_0\subset\ZZ$, compact window $W\subset\RR$, and $T_0>0$, the spatial-mean squared trace error satisfies (Eq.~(M30))
\begin{equation}
\limsup_{\rm Euler}\sup_{0\le T\le T_0} E_\ell(W,T)
\le C_{D_0,h,W,T_0}\frac{\pi}{b},
\label{eq:M30}
\end{equation}
using the initial step at zero and constants uniform on compact subintervals of $(0,\pi/2)$ (and Euler scale threshold possibly depending on $b$).
\item[(ii)] Taking the rational Euler limit first and then $b\to\infty$ towards any irrational angle attains $\Phi_*$ and the spatial-mean matrix fan on compact windows.
\item[(iii)] For every nondegenerate compact interval $K\subset(0,\pi/2)$, there exists a dense $G_\delta$ (residual) set of angles $\gamma\in K$ with $\gamma/\pi\notin\QQ$ such that the \emph{fixed irrational Hamiltonian} $H(\gamma)$ attains $\Phi_*$ and the full spatial-mean fan $\Omega_{m,v(X,T)}$ on every compact spacetime window along an increasing subsequence of scales $\ell_k\to\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), at $\gamma=l\pi/b$ the graded product weights of Ref.~\cite{WenCompanion2026} (Supplemental Material, S3, S5; BO, O13) give terminal parent fractions $s^A\chi_B/\chi_b$ and $s^B\chi_A/\chi_b$ ($s=e^{-h},\ \chi_n=\sum_{j=0}^{n-1}s^j$). Reversing $h\mapsto -h$ interchanges them and takes their complements while preserving their difference, keeping the ordinary solution and common terminal slot $g_*=(1-F_A-F_B)a_\alpha$ constant across the wall, with velocity $V_b=-c\partial_u\ln a_\alpha=a\sin p/\sin\alpha$ in the variable $p=2\arctan[\tan(\alpha/2)\tanh u]$ ($b a_\alpha\,du=dp/(2\alpha)$). The terminal sum selects the down-spin integrand $d_b(u;\zeta)=b a_\alpha(u)[1/2-m\sgn(V_b(u)-\zeta)]$, integrating directly to Eq.~\eqref{eq:M29}, which matches Collura, De Luca, and Viti~\cite{ColluraDeLucaViti2017} [Eqs.~(16)--(19), with $P=b$, $\tanh h_{\rm paper}=2m$, and $J$ restored].

Substituting $d_b$ into Eq.~\eqref{eq:M13} yields $\partial_u R_b=2m\kappa_\alpha*[b a_\alpha\sgn(V_b-\zeta)]$ with $R_b(-\infty)=-M_b$. Because $\int|w|\kappa_\alpha(w)\,dw=O(\alpha)$, $b a_\alpha=(1+O(\alpha^2))\frac{1}{2}\sech^2 u$, and $V_b/a=\tanh u+O(\alpha^2)$ uniformly, one obtains $\sup_{u,\zeta}|R_b(u;\zeta)-m(|\tanh u-v|-1)|\le Cm\alpha$. Inserting this bound into Eqs.~\eqref{eq:M25}--\eqref{eq:M26} on cells with trial parameters $v_i$ and refining proves Eq.~\eqref{eq:M30}. For clocks tending to zero, locality confines the change to a shrinking Euler interval.

Part (ii) follows immediately from Eq.~\eqref{eq:M30} and continuity of finite adaptive matrices in $\gamma$; approximating fixed strict records uniformly near $\gamma$ and applying Eq.~\eqref{eq:M30} also identifies the ordinary spectrum of $\Omega_{m,v}$ at the irrational target with the product spectrum, hence $D=(m,0)$, completing Proposition~\ref{prop:omega}(ii).

For (iii), fix $m$ and compact $K\subset(0,\pi/2)$. For each integer $n\ge 1$, let $U_n\subset K$ be the set of angles $\gamma$ for which \emph{some} integer scale $\ell\ge n$ on the infinite chain achieves spatial-mean trace error strictly below $1/n$ simultaneously for all block lengths at most $n$ on the window $|X|\le n$, uniformly over $0\le T\le n$ (using the actual angle $\gamma$ in $\Omega_{m,v}$). By finite-time locality at fixed $\ell$~\cite{NSY2019} and continuity of finite adaptive matrices, $U_n$ is open. Because every subinterval of $K$ contains rationals of arbitrarily large denominator $b$, Eq.~\eqref{eq:M30} and Cauchy--Schwarz make $U_n$ dense. Intersecting $\bigcap_{n\ge 1} U_n$ and removing $\pi\QQ$ yields a dense residual set of irrational angles with the stated subsequence convergence; locality transfers the result to compatible rings.
\end{proof}

Full-sequence equality at a given irrational angle requires $\limsup_{\rm Euler} A_\ell(T)\le A_*(T)$, equivalently Eq.~\eqref{eq:missing} for every limiting law. Whether the subsequence result extends to a set of full Lebesgue measure is also open. For collisions with different ordinary spectra, the signed current law remains to be determined even when the incoming signs are saturated.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25821339/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25821339}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}


\begin{thebibliography}{99}

\bibitem{ColluraDeLucaViti2017}
M. Collura, A. De Luca, and J. Viti, \emph{Analytic solution of the Domain Wall non-equilibrium stationary state},
\href{https://arxiv.org/abs/1707.06218v1}{arXiv:1707.06218v1}, Eqs.~(16)--(19).

\bibitem{Agrawal2019}
U. Agrawal, S. Gopalakrishnan, R. Vasseur, and B. Ware, \emph{Anomalous low-frequency conductivity in easy-plane XXZ spin chains},
\href{https://arxiv.org/abs/1909.05263v1}{arXiv:1909.05263v1}, Eqs.~(1)--(8), Fig.~1 and p.~3.

\bibitem{Prosen2014}
T. Prosen, \emph{Quasilocal conservation laws in XXZ spin-1/2 chains: open, periodic and twisted boundary conditions},
\href{https://arxiv.org/abs/1406.2258v2}{arXiv:1406.2258v2}, Secs.~3--5, Theorem~1, Eqs.~(36)--(47) and (53)--(55).

\bibitem{Pereira2014}
R. G. Pereira, V. Pasquier, J. Sirker, and I. Affleck, \emph{Exactly conserved quasilocal operators for the XXZ spin chain},
\href{https://arxiv.org/abs/1406.2306v3}{arXiv:1406.2306v3}, pp.~5--6, 16.

\bibitem{WenCompanion2026}
J. Wen, \emph{From Ordered Quantum Measurements to Generalized Hydrodynamics in a Bose Gas and a Spin Chain}, \companionref.

\bibitem{SM}
Supplemental Material, M1--M12 (spin transfer), Y.1--Y.3 (mixture exclusion) and Z.1--Z.6 (counterexample).

\bibitem{PopkovSchuetz2017}
V. Popkov and G. M. Sch\"utz, \emph{Solution of the Lindblad equation for spin helix states},
\href{https://arxiv.org/abs/1702.04586v1}{arXiv:1702.04586v1}, p.~7, Eqs.~(29)--(31).

\bibitem{ZhangKlumperPopkov2021}
X. Zhang, A. Kl\"umper, and V. Popkov, \emph{Chiral coordinate Bethe ansatz for phantom eigenstates in the open XXZ spin-1/2 chain},
\href{https://arxiv.org/abs/2107.13266v1}{arXiv:2107.13266v1}, Appendix~C, Eqs.~(102)--(111).

\bibitem{BluhmCapel2021}
A. Bluhm, \'A. Capel, and A. P\'erez-Hern\'andez, \emph{Exponential decay of mutual information for Gibbs states of local Hamiltonians},
\href{https://arxiv.org/abs/2104.04419v2}{arXiv:2104.04419v2}, Eq.~(23), Theorem~6.2 and Sec.~8.

\bibitem{NSY2019}
B. Nachtergaele, R. Sims, and A. Young, \emph{Quasi-Locality Bounds for Quantum Lattice Systems. Part I. Lieb--Robinson Bounds, Quasi-Local Maps, and Spectral Flow Automorphisms},
\href{https://arxiv.org/abs/1810.02428v2}{arXiv:1810.02428v2}, Sec.~3.3, Theorem~3.5 and Corollary~3.6(ii)--(iii).

\bibitem{TorchbearerWen2026}
J. Wen, M. Liu, and C.-K. Duan, \emph{Autonomous theoretical research with persistent memory and blinded verification}, Zenodo v1.1.0 (2026), \href{https://doi.org/10.5281/zenodo.25660333}{DOI 10.5281/zenodo.25660333}.

\end{thebibliography}
\end{document}